\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,xcolor}
\definecolor{ink}{HTML}{113858}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={A lower bound for hitting the three-dimensional faces of a hypercube},
 pdfauthor={Nicholas Beauchamp}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\file}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\repo}{https://github.com/OneMoreCupOfCoffee/three-face-hitting}
\newcommand{\src}[2]{\href{\repo/blob/v2/#1}{\file{#2}}}
\newcommand{\fac}{\mathcal F}
\newcommand{\bigfrac}{\frac{1\,828\,194\,353\,791\,421}{7\,680\,004\,237\,168\,416}}
\title{\vspace{-2.2em}\color{ink}\bfseries A lower bound for hitting the three-dimensional faces of a hypercube}
\author{\href{https://orcid.org/0009-0003-4940-3863}{Nicholas Beauchamp}}
\date{\small Preprint v2\quad\textbullet\quad 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(g(n,3)\) be the smallest number of vertices that meet every
three-dimensional coordinate face of the binary \(n\)-cube. We prove
that \(\lim_{n\to\infty}g(n,3)/2^n\) is at least
\(1\,828\,194\,353\,791\,421/7\,680\,004\,237\,168\,416\), approximately
\(0.23804600848\). The proof uses a local statistic that compares
pairs of three-faces sharing an edge. We assign a weight to each
pattern of omitted vertices on a five-face. Some weights are negative,
but their sum over the twelve facets of a six-face is always
nonnegative. Exactly 352 labelled patterns give equality.
At most seven of the fourteen facets of a seven-face can carry
such patterns. This restriction gives a positive lower bound on
the average weight. The finite inequalities and the averaging
argument are formalized in Lean~4.
\end{abstract}

\section{The problem and the bound}
Suppose someone specifies all but three bits of a binary string of
length \(n\). There are eight possible completions. How small can
a collection of strings be if it must contain a completion for every
choice of the three positions and every assignment of the remaining bits?

Fixing all but \(j\) coordinates of \(Q_n=\{0,1\}^n\) gives a
\emph{coordinate \(j\)-face}. The eight completions above form a
three-face. A set \(H\subseteq Q_n\) meeting every three-face is a
\emph{hitting set}. Identify each string with the set of positions of
its ones. If \(S\) records the specified ones and \(D'\) the three free
positions, the condition becomes
\[
 \forall S,D'\subseteq[n],\quad S\cap D'=\varnothing,\ |D'|=3
 \ \Longrightarrow\ \exists U'\subseteq D',\quad S\cup U'\in H .
\]
Write \(g(n,3)\) for the minimum of \(|H|\) under this condition.
In each half obtained by fixing one bit, \(H\) must meet every
three-face of that half. Thus \(g(n,3)\ge 2g(n-1,3)\) for \(n\ge4\), so
\(g(n,3)/2^n\) is nondecreasing.

Group the vertices by their number of ones modulo four. The three
free bits can add zero, one, two or three ones, so each group meets
every three-face. The smallest group has density at most \(1/4\).
It follows that the limit \(\gamma_3=\lim_{n\to\infty}g(n,3)/2^n\)
exists and is at most \(1/4\).

\begin{theorem}\label{main}
For every \(n\ge7\),
\[
 \frac{g(n,3)}{2^n}\ \ge\ \bigfrac
 -\frac{366\,928\,441\,322\,047}{8\,000\,000\,000\,000(n-4)}.
\]
In particular \(\gamma_3\ge\bigfrac\).
\end{theorem}

The right side first becomes positive at \(n=197\). The main interest
of the estimate is the lower bound it gives as \(n\) tends to infinity.

\paragraph{Comparison with earlier bounds.}
A hitting set omits no complete three-face. Baber~\cite[Theorem~2.1(ii)]{baber}
bounded the limiting density of the omitted vertices by \(0.76900\),
giving \(\gamma_3\ge0.23100\). Eriksson~\cite{eriksson} reports the bound
\(30\,426\,153/128\,000\,000=0.2377043203125\).
Our lower bound exceeds that fraction by approximately \(0.00034168817\).
The proof below is independent of both estimates. It leaves open
whether \(\gamma_3=1/4\). For the broader hitting problem
see Peji\'c~\cite[Section~1.1]{pejic}.

The constant \(\gamma_3\) also arises in a chain covering problem. Let \(N(n,r)\)
be the minimum number of chains in the Boolean lattice on \([n]\)
such that every strict \(r\)-term chain is contained in one of them.
Nagy and Patk\'os~\cite[Theorem~1.5]{np} prove
\(\lim_{n\to\infty}N(n,n-4)/n!=\gamma_3\), so Theorem~\ref{main}
gives the same lower bound for this limit.

\paragraph{Why look at seven dimensions?}
Mark the vertices that a hitting set omits. A facet of a cube is
a face obtained by fixing one of its free coordinates. The two
opposite facets defined by the same coordinate partition the vertices.
Thus the markings on these two facets determine the markings on
every other facet.

We will give each marked five-face a weight. On any six-face the
twelve facet weights have nonnegative sum. For a positive lower
bound on the average, we must control how often this sum vanishes.
In a seven-face the fourteen facets form seven opposite pairs.
If each pair has at most one facet with sum zero, at least seven
facets have positive sum. If both facets in a pair have sum zero,
their markings force at least ten of the other facets to have
positive sum. Section~\ref{compatibility} verifies this last
assertion by enumerating the possible markings on the pair.

\section{The score and the averaging argument}\label{overview}
A \emph{\(j\)-mask} is a set of omitted vertices of a \(j\)-face.
Call it \emph{legal} if it contains no complete three-face.
We write \(\fac(V)\) for the list of restrictions of \(V\) to its
facets. We count each facet once, even when several restrictions
give the same mask.

Let \(p\) be the density of omitted vertices in \(Q_n\).
We seek an upper bound on \(p\). Choose a uniform five-face
and let \(W\) be its mask. Since each vertex is equally likely
to be sampled, \(\E |W|=32p\). Section~\ref{score} adds five
correction terms to \(|W|/32\) and multiplies the result by \(D\)
to give an integer score \(S(W)\). The first lemma bounds how
much these corrections can reduce the mean. Write
\[
 D=61\,440\,000\,000\,000\,000,\qquad
 e_n=\frac{366\,928\,441\,322\,047}{8\,000\,000\,000\,000(n-4)}.
\]

\begin{lemma}\label{sample}
For \(n\ge5\), let \(W\) be the restriction of a legal \(n\)-mask
of density \(p\) to a uniform coordinate five-face.
Then \(\E S(W)\ge D(p-e_n)\).
\end{lemma}

Here a uniform face is obtained by choosing its free coordinates
uniformly and fixing each remaining bit by an independent fair coin.
To bound \(p\) from above we will bound the mean score from above.
Define the \emph{slack} in the affine estimate \(S(W)\le t-s|W|\) by
\[
 h(W)=t-S(W)-s|W|,\qquad
 t=46\,814\,479\,129\,311\,408,\qquad s=1\,059\,292\,104 .
\]
This slack can be negative on an individual five-face. We first
bound it below by a simpler weight \(f(W)\). The next lemma shows
that these weights have a positive average within every seven-face.

\begin{lemma}\label{local}
There is an isometry-invariant integer function \(f\) on five-masks
with \(f(W)\le h(W)\) for every legal \(W\).
For a six-mask \(V\), let \(F(V)=\sum_{W\in\fac(V)} f(W)\).
Then every legal seven-mask \(T\) satisfies
\[
 \sum_{V\in\fac(T)} F(V)\ \ge\ 7G,\qquad G=1\,495\,090\,752.
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{main} from the lemmas]
Take the complement of a hitting set and let \(p\) be its density.
Sample a uniform seven-face, then a uniform facet of it and then
a uniform facet of that six-face. The resulting five-face is uniform,
by invariance under coordinate permutations and bit flips. All three
restrictions are legal. Since there are fourteen and twelve choices
in the two facet steps, respectively, we obtain
\[
 \E h(W)\ge \E f(W)\ge \frac{7G}{14\cdot 12}=\frac G{24}.
\]
Expanding \(h\) gives
\(\E S(W)\le t-32sp-G/24\).
Combining this with Lemma~\ref{sample} yields
\[
 (D+32s)p\le t-G/24+D e_n.
\]
The hitting density is \(1-p\). The identity
\[
 1-\frac{t-G/24}{D+32s}=\bigfrac
\]
and \(D/(D+32s)\le1\) give the finite bound. Taking \(n\) to infinity
proves the claim about \(\gamma_3\).
\end{proof}

For this particular score, using only \(F(V)\ge0\) would drop
the term \(G/24\). The seven-dimensional argument thus adds
\(G/[24(D+32s)]\), approximately \(1.014\times10^{-9}\), to the
limiting bound with the same score. The comparison in Section~1
also accounts for the change of score.

\section{Five tests on a common root}\label{score}
The tests implement the flag-algebra method for hypercubes~\cite{baber}.
A test \(ab\) starts with an \(a\)-dimensional face, the \emph{root},
and compares two extensions to \(b\)-dimensional faces that intersect
precisely in that root. For example, test \(13\) compares two
three-faces sharing an edge. To each extension we assign a vector
that depends on its omissions. The test averages the inner product
of the two vectors. The reason for this choice is that two independent
extensions of a fixed root would have a nonnegative mean inner product.

We follow Eriksson's labelling convention, his selection of sixteen
four-face orbits and his four test shapes \(02,12,23,34\)~\cite{eriksson}.
We add test \(13\), introduce a constant term in test \(34\), and supply
new integer factors in the supplement~\cite{data}. All earlier factor
rows receive weight zero.

\subsection{Conventions and columns}
Number the vertices of \(Q_j\) by their binary integers, the first
coordinate being the least significant bit. In the code
\(\sum_{x\in W}2^x\), bit \(x\) is one if vertex \(x\) is omitted. A labelling chooses an origin and an ordering
of directions. The canonical code is the smallest code obtained from
all labellings. Index the orbits in increasing order of canonical code,
starting at zero. Use only legal masks in dimensions three and four.
In dimension four we call the following sixteen orbits \emph{active}.
\[
 252,341,364,367,368,369,370,371,372,373,374,375,376,377,378,379.
\]

The active orbits account for 724 of the 63,775 legal labelled masks.
This selection limits the calculation in Section~\ref{price}. In
test \(34\), only a pair of active facets can contribute a nonzero
interaction after we separate the constant terms.

Write \(U=16\,000\,000\,000\,000\), so \(D=3840U\).
In \src{cube5/extended.json}{extended.json}, an entry of the field
\file{extra} specifies a test, a root orbit, a row of integers and
weight one. There are 339 such rows. For a given test and root type,
stack all its rows. A feature vector is the indicated column of this
matrix divided by \(\sqrt U\), with the modification for \(34\) below.
If a block is absent its contribution is zero. Columns are numbered
starting at zero.

For test \(ab\), choose a uniform labelling of the five-face.
The first \(a\) directions give the root through the origin.
Two successive disjoint blocks of \(b-a\) directions extend the root.
In each extension, a parallel copy of the root is read in the original
order, translated by the specified bit flips. Use the same feature
function for both extensions and average their inner product over the
labellings. Denote the average by \(R_{ab}(W)\).
For \(12,23,13\) a noncanonical root reading contributes zero and
remains in the average.

\begin{description}
\item[\(02\).] The root is an omission bit. If the two individual flips
give bits \(u,v\) and the double flip gives \(w\), take column \(u+v+3w\).
Thus \((u,v,w)=(0,1,1)\) selects column \(0+1+3=4\), the fifth column.
\item[\(12\).] The edge codes \(0,1,3\) are canonical. Use as column
the two-bit code on the translated edge.
\item[\(23\).] The canonical square codes are \(0,1,3,6,7,15\). Use
the four-bit code on the translated square.
\item[\(13\).] Use the same root convention as for \(12\). Sort the
codes on the two singly translated edges as \(i\le j\). Let \(u\) be
the code on the doubly translated edge. Use column
\(i+j(j+1)/2+10u\). The last column for a full root in each of \(13,23\)
is omitted when it would give a completely omitted three-face.
\item[\(34\).] Read the geometric three-face root in a uniformly chosen
labelling giving its canonical code \(\sigma\). Use this one labelling
for both parallel translates. List in increasing order all bytes \(u\)
such that \(\sigma+256u\) is active. Each row is
\((d_0,\ldots,d_{\ell-1},c)\) for the \(\ell\) listed bytes.
Use \(c+d_i\) on the \(i\)-th listed byte and \(c\) on all others,
before dividing by \(\sqrt U\). An empty list gives zero.
\end{description}
Finally set
\[
 S(W)=D\left(\frac{|W|}{32}+
 R_{02}(W)+R_{12}(W)+R_{23}(W)+R_{13}(W)+R_{34}(W)\right).
\]
For \(34\), each of the forty geometric roots has probability \(1/40\).
For a root with \(r\) canonical readings, averaging over these readings
and using the unscaled integer entries gives each reading multiplier
\(D/(40rU)=96/r\). The number \(r\) is the size of the stabilizer
of the root mask, so \(r\mid 2^3\cdot3!=48\). For the other tests
there are \(2^5\cdot5!=3840=D/U\) labellings. Hence every test
contributes an integer to \(S(W)\).

\subsection{Conditioning on disjoint directions}
\begin{proof}[Proof of Lemma~\ref{sample}]
Generate a uniform labelled five-face by taking a uniform starting
vertex and an ordered list of five distinct directions. For each
test condition on the starting vertex and the root directions.
For \(34\) also condition on the canonical reading of this root.
This extra choice depends only on the root and is shared by the two
translates. If \(m=n-a\), each draw uses \(b-a\) of the \(m\) unused
directions. Each ordered disjoint pair of draws admits the same number
of completions to the original list. Consequently the two extensions
have the law of two independent draws conditioned to be disjoint.
In a two-direction draw the directions within a draw are distinct.

With the root data still fixed, let \(v_1,v_2\) be the vectors from
independent draws, \(X=\langle v_1,v_2\rangle\), and \(A\) the event
that the two draws are disjoint. Write \(q=\Pr(A)\). Independence gives
\(\E X=\|\E v_1\|^2\ge0\). If every squared norm is at most \(C\),
then \(X\le C\) by Cauchy--Schwarz. For \(0<q<1\),
\[
 0\le \E X
  =q\,\E[X\mid A]+(1-q)\,\E[X\mid A^c]
  \le q\,\E[X\mid A]+(1-q)C .
\]
Thus \(\E[X\mid A]\ge-C(1-q)/q\). When \(q=1\) the same conclusion
follows from \(\E X\ge0\). The bound holds uniformly over root data.

For singleton draws \(q=(m-1)/m\), so \((1-q)/q=1/(m-1)\).
For pairs, after the first draw we have \(m-2\) directions left,
giving
\[
 q=\frac{(m-2)(m-3)}{m(m-1)},\qquad
 \frac{1-q}{q}=\frac{4m-6}{(m-2)(m-3)}.
\]
The table gives the squared norm bounds \(C=C_{ab}\) multiplied by
\(U\). Compute them by summing the squares in each integer column.
For \(34\), include the baseline vector alone and its sum with
each column of differences.

\begin{center}
\begin{tabular}{cccr}
\toprule
Test & \(m\) & Draw size & \(U C\)\\
\midrule
02 & \(n\) & 2 & 22,987,958,566,806\\
12 & \(n-1\) & 1 & 4,073,405,393\\
23 & \(n-2\) & 1 & 315,631,334,887,826\\
34 & \(n-3\) & 1 & 32,498,249,059,406\\
13 & \(n-1\) & 2 & 58,754,278,204,849\\
\bottomrule
\end{tabular}
\end{center}
For \(n\ge5\), substitution gives \((1-q)/q\le4/(n-4)\) for \(02\)
and \((1-q)/q\le5/(n-4)\) for \(13\). Each singleton ratio is at most
\(1/(n-4)\). The sum of the five mean corrections is therefore
bounded below by the negative of
\[
 \frac{4C_{02}+C_{12}+C_{23}+C_{34}+5C_{13}}{n-4}=e_n .
\]
The expected omitted fraction on the five-face is \(p\).
Linearity of expectation now gives the assertion.
\end{proof}

\section{A finite lower bound for the slack}\label{price}
We now specify the integer function \(f\) in Lemma~\ref{local}.
Each entry pairs a decimal omission code with the weight assigned
to that mask and all its images under coordinate permutations
and bit flips. These 15 orbits contain 5,200 labelled masks.
Every other five-mask receives weight \(M=2\,000\,000\,000\).

\begin{center}
\small
\begin{tabular}{rr@{\hspace{1.2em}}rr@{\hspace{1.2em}}rr}
\toprule
Code & \(f\) & Code & \(f\) & Code & \(f\)\\
\midrule
1809235307&1773837864 &1811856767&990189704 &2129368959&\(-81397788\)\\
1809235819&0          &1876671855&\(-756135312\)&2130288510&1361509152\\
1809825131&1915428900 &1876671871&550212192 &2130574191&418535280\\
1811791723&1294148388 &1878915951&275688576 &2146155903&0\\
1811791742&181058052  &2044706686&1153178668&2147391359&1666476264\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{table}
For every legal five-mask, \(h(W)\ge f(W)\).
\end{lemma}
\begin{proof}
The calculation first bounds \(S(W)\) from above using data on
the ten four-dimensional facets of \(W\). This leaves only 6,078
presentations for which we need to evaluate the shared-edge test
exactly. For each of the 380 legal four-face orbits, we compute a
quantity \(A(P)\) for a representative facet \(P\). We describe its
contributions in turn. Each product below uses the unscaled integer
entries.

\paragraph{Density and the three smaller tests.}
Include \(24U|P|\) in \(A(P)\). Each omission is counted five times
across the ten facets, giving \(120U|W|=D|W|/32\).
For \(02,12,23\) add the sums of the corresponding products over
all 384 labellings of \(P\). Indeed, the first four directions and
origin in a five-face labelling identify a labelled facet. The final
direction is then forced.

\paragraph{The three-face root.}
Each geometric three-face belongs to two adjacent facets. For
each canonical reading of this root and each row of \(34\), split
the product of the two values into
\[
 (c+d_i)(c+d_j)=
 (c^2/2+c d_i)+(c^2/2+c d_j)+d_i d_j ,
\]
where an unlisted extension has \(d=0\).
Use the multiplier \(96/r\) for each of the \(r\) canonical readings.
Add the first two terms to \(A(P)\) and \(A(P')\) for the respective
facets. The last term contributes to an interaction \(I(P,P')\)
between the two facets. It vanishes unless both are active.
Every unordered adjacent pair of facets determines one such root.

\paragraph{The shared-edge test.}
For each oriented edge and each unordered partition of its other
four directions into pairs, let \(u,v\) be the two column entries in
one row of \(13\). We obtain \(8uv\) because the directions within each
pair and the two pairs themselves can each be ordered in two ways.
Replacing \(8uv\) by \(4u^2+4v^2\) increases the sum by \(4(u-v)^2\).
This separates the two extensions.
An oriented edge and a specified pair of extension directions belong
together to exactly two four-facets. Add \(2u^2\) to the sum for each such
facet, and likewise for \(v\).
Write \(B(P)\) for the portion of \(A(P)\) so obtained and
\(J(W)\) for the exact contribution of test \(13\).

It follows that, writing \(I\) for the sum of the interactions on
unordered adjacent pairs,
\[
 S(W)=\sum_{P\in\fac(W)}\bigl(A(P)-B(P)\bigr)+I+J(W)
 \ \le\ \sum_{P\in\fac(W)}A(P)+I .
\]
Each facet quantity sums over all relevant labellings, so it depends
only on the orbit of the facet. We distinguish two cases.

\paragraph{No active facet.}
Here \(I=0\). Since \(\sum_P|P|=5|W|\), the sum of the ten
terms \(A(P)+s|P|/5\) is at most ten times their maximum.
Evaluating the four-face table gives
\[
 S(W)+s|W|\ \le\
 \max_{P\ {\rm inactive}}\bigl(10A(P)+2s|P|\bigr)
 =46\,814\,474\,650\,873\,136 .
\]
Subtracting this value from \(t\) gives \(4\,478\,438\,272>M\).

\paragraph{At least one active facet.}
Orient such a facet as the lower half, with its canonical code \(x\).
For each of the sixteen choices of \(x\), try every legal upper
four-mask \(y\). A crossing three-face is completely omitted exactly
when its two parallel squares are both fully omitted. Hence the pair
is legal precisely when the bitwise intersection of \(x\) and \(y\)
contains no complete square. For every surviving pair form
\(W=x+2^{16}y\) in code notation. Compute
\[
 b=t-s|W|-\sum_{P\in\fac(W)}A(P)-I .
\]
If \(b\ge M\), the upper bound on \(S\) gives \(h(W)\ge b\ge M\ge f(W)\).
Otherwise test \(b+\sum_P B(P)-J(W)\ge f(W)\) directly. This expression
is exactly \(h(W)\). The counts in the separate integer implementation
\src{cube5/price_check.py}{price_check.py} are as follows.
\begin{center}
\begin{tabular}{lr}
\toprule
Presentations after the legality test & 832,309\\
Presentations requiring the exact edge products & 6,078\\
Presentations with \(h(W)<M\) & 137\\
Failed lower bounds & 0\\
\bottomrule
\end{tabular}
\end{center}
The counts include repeated presentations. Direct summation over all
3,840 labellings on each listed representative also gives the displayed
weight exactly. This completes the pointwise bound.
The Lean verification uses a different reduction of the same inequality,
described in Section~\ref{verification}.
\end{proof}

\section{Compatibility in dimensions six and seven}\label{compatibility}
The table gives a negative weight to each of two five-mask orbits.
We now show that whenever either occurs on a facet of a six-face,
the weights on the other facets more than compensate for it.
Let \(Z\) consist of the six-masks whose twelve facet weights are
all zero. Each facet of a mask in \(Z\) must be an image of one of
the two zero-weight entries in Section~\ref{price}.

\begin{lemma}\label{six}
For every six-mask \(V\), either \(V\in Z\) and \(F(V)=0\), or
\(F(V)\ge G\). There is a legal six-mask outside \(Z\) with \(F(V)=G\).
\end{lemma}
\begin{proof}
Put \(c=G/6=249\,181\,792\). If each opposite pair has total
weight at least \(c\), then \(F(V)\ge6c=G\). Otherwise choose a
pair with total weight below \(c\), putting the lighter facet
first. Its weight is less than \(c/2\), which leaves just four
orbits. The second facet must also occur in the table, since
even the smallest listed weight gives \(M-756\,135\,312>c\)
when added to the default weight.

Map the first member to its table representative \(x\), using the
same transformation on the second member \(y\). Write \(x_{i,b}\)
for the code after fixing bit \(i\) to \(b\), deleting that bit and
retaining the order of the others. For each of the four choices of \(x\),
try all 5,200 labelled masks \(y\) and retain the pairs with \(f(x)\le f(y)\)
and \(f(x)+f(y)<c\). For each retained pair the remaining ten weights are
\[
 f\bigl(x_{i,b}+2^{16}y_{i,b}\bigr),\quad 0\le i<5,\quad b=0,1 .
\]
In increasing order of \(x\), the four representatives give
\(1312,3392,1872,1312\) pairs, respectively. Of the resulting 7,888 presentations,
two have all weights zero. In every other case the twelve weights
sum to at least \(G\). The enumeration includes illegal masks,
so it applies in particular to every legal mask.

The code \file{0xebbd7ffe7eeb977f} gives a legal six-mask. Four
facets have weight zero, four have weight \(-81\,397\,788\),
two have weight \(-756\,135\,312\) and two have weight
\(1\,666\,476\,264\). These weights sum to \(G\), so the gap
is sharp for this particular table and family \(Z\).
\end{proof}

\begin{lemma}\label{seven}
If a seven-mask has two opposite facets in \(Z\), at most two of its
other twelve facets are in \(Z\).
\end{lemma}
\begin{proof}
To generate \(Z\), take all ordered pairs \(x,y\) of labelled
five-masks of weight zero. Retain \(x+2^{32}y\) if the ten weights
in the preceding display are all zero. This gives 352 distinct
six-masks. Of these, 32 omit 44 vertices and 320 omit 52.

Now take any ordered pair \((u,v)\in Z^2\) as opposite facets of
a seven-mask. The other twelve facets have codes
\[
 u_{i,b}+2^{32}v_{i,b},\qquad 0\le i<6,\quad b=0,1.
\]
Count how many of these codes belong to \(Z\) by exact integer
comparison. The count is zero for 121,792 ordered pairs and two
for the remaining 2,112. This exhausts all \(352^2\) pairs.
Both enumerations are implemented in
\src{cube5/overlap_audit.py}{overlap_audit.py}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{local}]
Lemma~\ref{table} gives \(h(W)\ge f(W)\). For the second assertion,
group the fourteen facets of a seven-mask into seven opposite pairs.
If every pair contains a facet outside \(Z\), Lemma~\ref{six} gives
at least \(G\) per pair, for a total of at least \(7G\). If both
members of some pair belong to \(Z\), Lemma~\ref{seven} places at
least ten facets outside \(Z\). In that case the sum is at least
\(10G\), since all the terms are nonnegative.
\end{proof}

\section{Formal verification and reproducibility}\label{verification}
The versioned supplement~\cite{data} includes the proof sources, integer
data, verification instructions and a separate arithmetic check. The
entry point is \src{bridge/ThreeFaceStrong.lean}{ThreeFaceStrong.lean}.
The declaration \file{finite} states the finite inequality with the
minimum over hitting sets. The declaration \file{hitting} expands the
subset condition and gives the eventual lower bound with arbitrary
positive tolerance. Monotonicity gives existence of the limit as
explained in Section~1. The chain-cover consequence and historical
comparison rely on the cited literature.

\paragraph{The finite computation.}
Lean represents a hit by \file{true}. The integer tables use a one
for an omission. \src{bridge/ExactFive.lean}{ExactFive} defines the
five experiments, and \src{bridge/FiveData.lean}{FiveData} contains
the columns and their squared norm checks.
The formal calculation uses \(48!\,h(W)\) to clear denominators,
so all weights must be multiplied by the same factor in comparisons.
It uses symmetry, upper estimates and verified tables of squared
differences to eliminate masks in groups. The proof of the one-sided
comparison is \file{OverlapBridge.lower}. The different enumeration
in Section~\ref{price} allows a reader to test the numerical certificate
without reproducing these optimizations.

\paragraph{The transfer.}
The formal proof uses the local weights to bound sums of the actual
slacks. For the seven-face comparison it suffices to certify
nonmembership by absence of a residue from a table modulo \(32\,749\).
A collision can prevent detection of a nonmember but cannot certify
a member as absent. The proof of the resulting lower bound on the sum of slacks is
assembled in \file{StrongLift.finishAt}. The theorem does not assume
a numerical search outcome or the output of a Python script.

\newpage
\paragraph{Checks and limitations.}
The source build used Lean~4.34.0 and Mathlib at commit
\file{5ed2965}. The project replay covered 160 modules. The selected
export was also checked with Nanoda, permitting only propositional
extensionality, classical choice and quotient soundness.
Checking an export does not by itself authenticate the imported
libraries or establish that a formal statement represents its intended
mathematical problem. The supplement includes the definitions and
instructions for rebuilding from source. The numerical factors and
cutoffs were chosen after exploratory calculations.

\paragraph{Contributions and use of AI.}
Nicholas Beauchamp directed the investigation of shared patterns in
covering problems and requested formal verification. OpenAI Codex was
used extensively to devise and test the construction, select the
integer certificate, develop the proofs, implement the Lean and Python
code, and draft and revise the text. Anthropic Claude assisted with
review of a prior draft and reported checking the exported proof.
AI generated most of the text. At the first submission, Nicholas
Beauchamp reported that a human had checked and understood part of the
mathematics. The paper has not been peer reviewed.

\end{document}